\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Sharp reconstruction from higher products}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp Reconstruction of Polarized Calabi--Yau Varieties from the First Higher-Product Class},
  pdfkeywords={Calabi--Yau varieties, categorical reconstruction, A-infinity categories, Hochschild cohomology, Chow forms, formality}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Db}{\mathrm D^b}
\newcommand{\im}{\operatorname{im}}
\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\operatorname{HH}}
\allowdisplaybreaks[2]
\begin{document}
\title{Sharp Reconstruction of Polarized Calabi--Yau Varieties from the First Higher-Product Class}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{December 15, 2026}
\maketitle
\begin{abstract}
Let $X$ be a strict Calabi--Yau $n$-fold over $\CC$ and let $L$ be very ample. Put $k_*=\lfloor n/2\rfloor+1$. We recover $(X,L)$ from the marked Yoneda algebra of $\OO_X,L,\ldots,L^{k_*}$ and the Hochschild class of $m_{n+2}$, the first possible higher multiplication. Splitting $n+1$ sections between two Koszul complexes gives a determinant equal to the Chow form with multiplicity one. The same objects suffice for reconstruction in the marked triangulated category. We prove that the marked dg category on $\OO_X,L,\ldots,L^j$ is formal exactly when $j<k_*$, without a normal generation hypothesis. For smooth complete intersections of fixed multidegree in ordinary projective space, let $D$ be the largest defining degree. The minimum number of consecutive marked objects needed for reconstruction is $1+\min\{k_*,D\}$ with the first higher class and $D+1$ with the Yoneda algebra alone. For hypersurfaces and intersections of two equal-degree hypersurfaces, we construct equivariant linear embeddings of the equation space and the exterior square of the equation space, respectively, into Hochschild cohomology. Reconstruction from the marked algebra and the first higher class also holds over local Artin bases.
\end{abstract}


\section{Introduction}\label{sec:intro}
How many consecutive powers of a very ample line bundle determine a polarized variety? For a smooth quintic threefold $X$ with $L=\OO_X(1)$, the compositions among the three line bundles $\OO_X,L,L^2$ see only polynomials of degrees at most two. The entire graded Yoneda algebra of this triple is therefore independent of the quintic equation, up to marked isomorphism. We show that one additional class, represented by the operation $m_5$, recovers the equation. Two consecutive powers cannot distinguish the members of this family even if one retains all their higher products.

This example raises two questions in arbitrary dimension. How short can one make the list of objects, and how far into the higher multiplications must one go? Our answers depend on the relation between the dimension of the variety and the degrees of its equations.

\subsection*{The reconstruction data}
Let $X$ be a connected smooth projective complex variety of dimension $n\ge1$ with $K_X\simeq\OO_X$ and $H^i(X,\OO_X)=0$ for $0<i<n$. We call such a variety a strict Calabi--Yau $n$-fold. For a very ample line bundle $L$ set
\[
 B_j(X,L)=\bigoplus_{0\le a,b\le j}\operatorname{Ext}^*(L^a,L^b),
 \qquad k_*=\left\lfloor\frac n2\right\rfloor+1,\qquad \ell=n+1-k_* .
\]
The block with last index $j$ consists of $j+1$ objects. We mark the object idempotents in order. Thus an isomorphism of marked graded algebras preserves the grading and carries each distinguished idempotent to the one with the same index. We choose no bases in the individual Ext spaces. Tensoring by $L^{-a}$ identifies the block starting at $L^a$ with the block of the same length starting at $\OO_X$.

A strictly unital minimal $A_\infty$-model has Yoneda multiplication $m_2$ and operations $m_r$ of degree $2-r$. By Kodaira vanishing, Serre duality and strictness, the only Ext degrees are $0$ and $n$. Consequently the first possible higher multiplication has arity $n+2$. Write
\[
 \eta_{X,j}=[m_{n+2}]\in\HH^{n+2}_{-n}(B_j(X,L)),
 \qquad \eta_X=\eta_{X,k_*}.
\]
We use normalized Hochschild cochains relative to the object idempotents. The superscript is the arity and the subscript is the internal degree. Section~\ref{sec:sharpthreshold} proves independence of the minimal model.

\subsection*{Reconstruction from a single higher class}
Theorems~\ref{thm:firstproduct} and~\ref{thm:chowdet} give our first main result.
\begin{quote}
The pair $(B_{k_*}(X,L),\eta_X)$ determines $(X,L)$. It recovers the Chow form of the complete embedding by $L$ up to a nonzero scalar, with multiplicity one.
\end{quote}
The proof splits $n+1$ sections into groups of sizes $k_*$ and $\ell$. Each group defines a Koszul complex in the block. The differential on the twisted Hom complex between them has only two contributions. The binary product acts along each of the two Ext rows, and $m_{n+2}$ connects their opposite ends. Changing the representative of $\eta_X$ conjugates the differential by a polynomial change of basis. For a universal tuple the resulting complex computes the incidence of hyperplanes with $X$, and its torsion determinant gives the Chow form.

At the triangulated level, Theorem~\ref{thm:truncated} recovers any smooth projective $n$-fold with very ample $L$ from the thick subcategory generated by the same ordered objects. This argument uses only exact equivalences preserving the marking. For strict Calabi--Yau varieties, Theorem~\ref{lem:relativeincidence} also recovers polarized deformations over local Artin $\CC$-algebras from the relative marked algebra and its relative class.

\subsection*{Formality and the number of objects}
Theorem~\ref{thm:formalitythreshold} shows that for every very ample $L$ the marked dg category on $\OO_X,L,\ldots,L^j$ is formal exactly for $j<k_*$. Cyclicity forces each nonzero higher product to contribute to a closed walk with a prescribed number of upward steps. For nonvanishing at $j=k_*$, we use interpolation on a finite linear section of $X$. Point separation on that section replaces the assumption that the section ring is generated in degree one.

Reconstruction can occur before the onset of nonformality. For smooth Calabi--Yau complete intersections in ordinary projective space, fix the multidegree, discard linear equations by passing to the linear span, and let $D$ be the largest remaining degree. Theorem~\ref{thm:optimalCI} gives the following exact counts for distinguishing all members up to polarized isomorphism.
\begin{quote}
The minimum number of consecutive marked objects is $1+\min\{k_*,D\}$ for the pair $(B_j,\eta_{X,j})$, and the same minimum holds for marked triangulated or enhanced thick subcategories. The minimum for $B_j$ alone is $D+1$.
\end{quote}
If $D>k_*$, operations of arity below $n+2$ cannot separate the family at the minimum length. If $D\le k_*$, the binary products already give generators of the homogeneous ideal. These two cases explain the different roles of $m_5$ for the five ordinary projective complete-intersection Calabi--Yau threefold families. Each entry in the last two columns counts objects, including $\OO_X$.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Multidegree & Equations visible in $B_2$ & $B_j$ alone & $(B_j,\eta_{X,j})$\\
\midrule
$(5)$          & None                & 6 & 3\\
$(2,4)$        & One quadric         & 5 & 3\\
$(3,3)$        & None                & 4 & 3\\
$(2,2,3)$      & Two quadrics        & 4 & 3\\
$(2,2,2,2)$    & All four quadrics   & 3 & 3\\
\bottomrule
\end{tabular}
\end{center}
In all five families $\eta_{X,2}$ is nonzero. For the intersection of four quadrics it is unnecessary for reconstruction. More generally, the reconstruction theorem for threefolds applies to every very amply polarized strict Calabi--Yau threefold, with no restriction on Picard rank.

\subsection*{Linear recovery of equations}
For a hypersurface or an intersection of two hypersurfaces of the same degree, the algebra at $j=k_*$ is fixed by the ambient marking of Section~\ref{sec:lineargeometric}. Polynomial homotopy transfer gives natural $\operatorname{GL}(V)$-equivariant linear injections (Theorem~\ref{thm:geometricembedding})
\begin{align*}
 \operatorname{Sym}^{n+2}V &\lhook\joinrel\longrightarrow\HH^{n+2}_{-n}(B_{n,1}),&& \dim V=n+2,\\
 \bigwedge^2\operatorname{Sym}^dV &\lhook\joinrel\longrightarrow\HH^{2d-1}_{-(2d-3)}(B_{2d-3,2}),&& \dim V=2d.
\end{align*}
The images of $f$ and $f_1\wedge f_2$ are the respective first higher-product classes. Evaluation at points detects the first map. Binary B\'ezoutians on projective lines detect the second map on the entire exterior square, including nondecomposable tensors. For quintics and pairs of cubics in dimension three, this gives subrepresentations of dimensions $126$ and $1540$, respectively.

\subsection*{Relation to earlier work}
\paragraph{Reconstruction and markings.}
Bondal--Orlov reconstruction \cite{BO} applies when the canonical or anticanonical bundle is ample. For categorical Torelli questions involving distinguished subcategories, see the survey \cite{PertusiStellari}. Huybrechts--Rennemo \cite{HuybrechtsRennemo} recover Jacobian-ring data from a Kuznetsov component with additional functorial structure. For two smooth quintic threefolds, Ouchi's preprint \cite[Theorem~1.1]{Ouchi} deduces isomorphism from an equivalence of the full unmarked derived categories. Our quintic result specifies three line bundles in order and recovers the equation from their graded morphisms and $[m_5]$. We make no claim that an arbitrary equivalence of unmarked categories identifies those bundles.

\paragraph{Higher products on line bundles.}
Polishchuk \cite[Lemma~3.4 and the proof of Theorem~1.1]{PolishchukExtensions} detects the first possible higher class in arity $n+2$ on the extended homogeneous coordinate algebra of all integral powers of a line bundle. His argument uses an exact Koszul complex extending from $\OO_X$ to $L^{n+1}$. We split the sections between two complexes so that neither requires a power above $L^{k_*}$. Lekili--Ueda \cite[Section~5]{LekiliUeda} reconstruct families of polarized schemes from full minimal structures on generators by recovering the associated $\ZZ$-algebras. Our construction uses a single higher class and does not assume that the block generates the ambient category.

\paragraph{The quintic and the quartic.}
Douglas, Govindarajan, Jayaraman and Tomasiello \cite{DGJT} studied the three-term complex with terms $\Omega^4(4),\Omega^3(3),\Omega^2(2)$ restricted from $\PP^4$ to a quintic. Their analysis involves a higher differential $\delta_4$ and a sextic superpotential term linear in the quintic coefficients (see (2.3), Section~3 and (4.4) of the preprint). The connection with our triple is concrete. Up to constant lines, $\Omega^4(4)=\OO(-1)$, and the exterior powers of the Euler sequence give
\begin{gather*}
 0\longrightarrow\OO(-2)\longrightarrow\OO(-1)^5
   \longrightarrow\Omega^3(3)\longrightarrow0,\\
 0\longrightarrow\OO(-3)\longrightarrow\OO(-2)^5
   \longrightarrow\OO(-1)^{10}\longrightarrow\Omega^2(2)\longrightarrow0 .
\end{gather*}
These sequences remain exact on restriction. After a common twist by $\OO(3)$, the triple generates the same thick subcategory as $\OO_X,L,L^2$. The two ordered generating triples differ, so equality of their thick closures alone does not identify their marked Yoneda algebras or their higher classes.

Seidel \cite[Lemma~10.11]{SeidelQuartic} detects nonformality on a degenerate quartic surface by restricting a Koszul resolution of a point and examining the differential between two rows. Nohara--Ueda \cite[proof of Lemma~2.1]{NoharaUeda} study the torus-invariant Hochschild classes for a restricted Beilinson collection on a degenerate hypersurface. We use incidence for arbitrary tuples of hyperplanes to recover the embedded variety and determine the minimum length among consecutive powers. For K3 surfaces the two-object formality assertion already follows from Davison \cite[Lemma~4.5 and Corollary~4.9]{Davison}, as explained in Section~\ref{sec:formality}.

\paragraph{Equation tensors and Chow forms.}
In a graded exterior-algebra model associated with hypersurface fibrations, Ballard, Deliu, Favero, Isik and Katzarkov \cite{BDFIK} identify the $d$-ary operation on generators with the polarization of the degree-$d$ form (Theorem~5.1 and Proposition~5.10 in the preprint). For complete intersections see also Baranovsky \cite[Proposition~4]{Baranovsky} on the Koszul dual algebra, and for the formalism of noncommutative divisors see Seidel \cite[Section~2]{SeidelDivisors}. The linear maps here take values in the Hochschild cohomology of a fixed block of line bundles. The determinant interpretation of Chow forms and the underlying resultant identities are classical \cite{EisenbudSchreyer,DAndreaDickenstein}. We construct the required complex from the marked block and prove its invariance under a change of Hochschild representative.

\paragraph{The case of curves.}
For finite Ext algebras of pointed curves and their higher classes see Fisette--Polishchuk \cite{FisettePolishchuk} and Polishchuk \cite{PolishchukModuli}. In dimension one our reconstruction gives a uniform incidence proof of an existing consequence of Hua--Polishchuk \cite[Lemma~2.1 and Theorem~2.4]{HuaPolishchuk}. Their Feigin--Odesskii bracket is obtained from triple Massey products and determines the elliptic curve. Line bundles of the same positive degree on an elliptic curve differ by translation.

To see why the class $[m_3]$ suffices in this comparison, take a nonzero $\phi\in\operatorname{Ext}^1(L,\OO_X)$ and a section $x\in H^0(L)$ annihilated by $\phi$ under the Serre pairing. Both adjacent binary products in $(\phi,x,\phi)$ vanish. For a relative cochain $g$ of arity two and internal degree $-1$, the coboundary evaluated on the triple consists only of the two end terms. Since $g(\phi,x)$ and $g(x,\phi)$ are scalar multiples of the respective identities, the change in $m_3(\phi,x,\phi)$ belongs to $\CC\phi$. It vanishes in the quotient $\operatorname{Ext}^1(L,\OO_X)/\CC\phi$ in the Massey-product formula of \cite[Lemma~2.1]{HuaPolishchuk}. This recovers the bracket up to trace normalization.

The plane cubic Poisson description and the Jacobian bracket of a pencil of quadrics also have precedents \cite{HuaPolishchuk,MarkarianPolishchuk,PolishchukSecants}. Nordstrom--Polishchuk \cite[Proposition~3.1]{NordstromPolishchuk} express the elliptic bracket linearly in an anticanonical equation using ambient higher products. Markarian--Polishchuk \cite[Proposition~2.2.2 and Theorem~A]{MarkarianPolishchukGrassmannian} obtain a Pl\"ucker-linear Poisson description of elliptic linear sections using Koszul resolutions and twisted complexes. These results concern Poisson bivectors. Section~\ref{sec:lineargeometric} works directly with the Hochschild class of the block in every positive dimension.

\section{Marked blocks and Koszul incidence}\label{sec:incidence}
For a line bundle $L$ on a smooth connected projective variety $X$, put
\[
 \mathcal C_k(X,L)=\operatorname{thick}\langle\OO_X,L,\ldots,L^k\rangle\subset\Db(X).
\]
All subcategories here are full. Thick closure means closure under shifts, cones, finite sums and summands. We keep the displayed ordered objects as markings. No admissibility is assumed. The following incidence argument works uniformly in dimension and does not require the Calabi--Yau hypothesis.

\Needspace{10\baselineskip}
\begin{lemma}[Incidence from a truncated block]\label{lem:foursectionincidence}
Let $L,M$ be line bundles on smooth connected projective varieties $X,Y$ and $k\ge1$. Assume that $L$ is globally generated, $H^0(X,L)\ne0$, and there is a $\CC$-linear exact equivalence
\[
 \Psi:\mathcal C_k(X,L)\simeq\mathcal C_k(Y,M),\qquad \Psi(L^i)\simeq M^i\quad(0\le i\le k).
\]
After identifying their section spaces by the adjacent Hom isomorphism, suppose two $k$-tuples of sections on $X$ have no common zero between them. Then their transformed $2k$ sections have no common zero outside the base locus of $M$. Furthermore, their common zero locus on $Y$ cannot be finite and nonempty, even inside the base locus.
\end{lemma}
\begin{proof}
Write $V=H^0(X,L)$ and $W=H^0(Y,M)$. After choosing identifications of the displayed objects, let $A_i:V\to W$ be the isomorphism on adjacent degree-zero Hom spaces. For $0\le i<k-1$ the commutativity of the multiplication maps gives
\[
 A_i(u)A_{i+1}(v)=A_i(v)A_{i+1}(u)\quad(u,v\in V).
\]
Fix a nonzero $u$ and trivialize $M$ over the function field of $Y$. The identity implies that $A_{i+1}=q A_i$ for a rational function $q$ with $qW=W$. A nonzero finite-dimensional complex vector space of rational functions stable under multiplication by $q$ implies that $q$ satisfies the characteristic polynomial of that multiplication, hence is constant since $\CC$ is algebraically closed. Rescaling the identifications makes every $A_i$ equal to one map $A$. This step is vacuous for $k=1$.

For a $k$-tuple $s$, let $K_s$ be the Koszul complex with term $L^j$ of multiplicity $\binom kj$ in degree $j-k$. It is perfect, has support exactly the common zero set of $s$, and is in the marked thick subcategory. Its filtration by the tails of the complex gives maps $L^k\to K_s\to\OO_X[k]$ and graded pieces $L^j[k-j]^{\oplus\binom kj}$.

Apply $\Psi$ to the tower of tail triangles and then derived restriction to any point $y\in Y$. The exact couple of this finite tower gives a filtration spectral sequence, with its first differential induced by the successive connecting maps. The first page has just one row, with the fibers of $M^j$ in total degree $j-k$. The differential on this row is the transformed Koszul differential. Higher differentials vanish because they change rows. In particular, the image $\Psi(K_s)$ has support exactly the common zero set of $A(s)$, by derived Nakayama and exactness of a Koszul complex of scalars if one scalar is nonzero. This argument does not assume that $\Psi$ extends to an equivalence of the ambient categories or lifts to a dg functor.

If $y$ is a common zero of both transformed tuples, all their fiber differentials vanish. At $y$ the extremal maps $\Psi(K_s)\to\OO_Y[k]$ and $M^k\to\Psi(K_t)$ induce isomorphisms on the respective extremal one-dimensional cohomology spaces in degrees $-k$ and $0$. For a section $u$ of $M$ nonzero at $y$, the composition
\[
 \Psi(K_s)\longrightarrow\OO_Y[k]
 \xrightarrow{u^k[k]}M^k[k]\longrightarrow\Psi(K_t)[k]
\]
is nonzero after derived restriction to $y$, hence is a nonzero morphism. This contradicts the complete Ext orthogonality of $K_s,K_t$ on $X$, whose supports are disjoint. Thus there is no common zero outside the base locus.

For the second assertion, if the common zero set is nonempty and finite, the perfect complex $\mathbf R\mathcal Hom_Y(\Psi(K_s),\Psi(K_t))$ has exactly that support. Indeed, over a point where both derived fibers are nonzero their tensor product, with the first factor dualized, is nonzero over the residue field. A nonzero perfect complex with finite support has nonzero derived global sections because the hypercohomology spectral sequence has only the column of degree-zero sheaf cohomology. This again contradicts complete Ext orthogonality. The proof requires neither proper intersections nor any hypothesis on the dimension of the base locus.
\end{proof}

\Needspace{10\baselineskip}
\begin{theorem}[Truncated categorical Torelli]\label{thm:truncated}
Let $L$ be globally generated on $X$, let $H^0(Y,M)\ne0$, and let $\Psi$ be as in Lemma~\ref{lem:foursectionincidence}. Identify the complete section spaces using $A$. If $2k>\dim X$, then the reduced closure of the rational image of $Y$ under $|M|$ is contained in the image of $X$ under $|L|$ in the common projective space.

In particular, if both $L$ and $M$ are very ample, $X,Y$ have dimension $n$, and $k=\lceil(n+1)/2\rceil$, the marked equivalence implies $(X,L)\simeq(Y,M)$. An equivalence of these thick subcategories is enough. An equivalence of the full derived categories is not required.
\end{theorem}
\begin{proof}
Let $S_X$ denote the closed image of $X$ in $\PP(V^*)$ and $p$ any point outside $S_X$. Hyperplanes through $p$ have no base point on $S_X$. By the incidence dimension bound, a general choice of $2k$ hyperplanes through $p$ misses $S_X$ when $2k>\dim X$. Equivalently, for every point of $S_X$ imposing vanishing of all $2k$ sections on the parameter space has codimension $2k$, which is larger than $\dim S_X$. Split the chosen hyperplanes into two groups of $k$. Independence of all $2k$ sections is not required. If $p$ were in the image of $Y$ outside its base locus, those two groups would have a common zero there, contrary to Lemma~\ref{lem:foursectionincidence}. Thus the rational image lies in the closed $S_X$. If both bundles are very ample, use the inverse marked equivalence to get the reverse inclusion. Equality of the closed reduced embedded images proves the assertion, with the polarizations identified by the common projective space.
\end{proof}

\begin{remark}
For a very ample $L$ and $2k>\dim X$, the proof gives an intrinsic test for the embedded set from the marked thick category. Use a realization of each Koszul complex by a tower of tail triangles with the prescribed graded pieces and successive connecting maps. Such towers exist, and the derived-fiber argument in Lemma~\ref{lem:foursectionincidence} applies to every realization of this kind, so no uniqueness of convolutions or choice of enhancement is required. With these choices, a point $p\in\PP(H^0(L)^*)$ lies on $X$ if and only if every two $k$-tuples of sections in its annihilator give nonorthogonal Koszul objects. Indeed, at a point of $X$ the extremal-map composition using $u^k$ is nonzero, while outside $X$ some two tuples have disjoint zero loci. Thus the set and its reduced closed subscheme are reconstructed. The bound of $\lceil(n+1)/2\rceil+1$ marked objects is uniform. Theorem~\ref{thm:optimalCI} shows that the optimal length for a particular family can be smaller.
\end{remark}

\section{The first higher class and the Chow form}\label{sec:sharpthreshold}
Throughout this section $X$ is a strict Calabi--Yau $n$-fold and $L$ is very ample. Recall the notation $V=H^0(X,L)$ and
\[
 k_*=\left\lceil\frac{n+1}{2}\right\rceil,\qquad
 \ell=\left\lfloor\frac{n+1}{2}\right\rfloor,\qquad
 B_k=\bigoplus_{0\le i,j\le k}\operatorname{Ext}^*(L^i,L^j).
\]
The algebra $B_k$ has the distinguished ordered object idempotents, and its multiplication is composition. By Kodaira vanishing, Serre duality and strictness, all its morphisms have degree $0$ or $n$. Degree-zero morphisms other than scalar multiples of the object identities strictly increase the object index (for homogeneous morphisms in a single Hom summand). Degree-$n$ morphisms weakly decrease it. These observations include the cases $n=1,2$. The higher products are understood in object-marked, strictly unital, minimal models. Homotopy transfer can be made relative to the product of the scalar identity algebras of the objects, either on a nonnegatively graded \v{C}ech model or on the Dolbeault model. See \cite{KellerAinfty}.

We use cohomological grading and the suspended bar convention throughout the higher-product arguments. Write $s:B_k\to B_k[1]$ for suspension of degree $-1$. The suspended structure maps $b_r=s m_r(s^{-1})^{\otimes r}$ have degree one, with tensor products of graded maps evaluated using the Koszul sign rule. We use the commutator of their coderivation extensions. In particular the Hochschild differential on suspended cochains is $[b_2,-]$. The same convention is used after passing to finite sums of shifted objects. In these shifted morphism spaces a twisting matrix $\delta$ has degree one, so $s\delta$ has degree zero. In suspended notation the twisted differential is the sum of insertions
\[
 sD(h)=\sum_{a,b\ge0} b_{a+b+1}\big((s\delta_t)^{\otimes a},sh,(s\delta_s)^{\otimes b}\big),
\]
where the structure maps are extended to shifted matrices with the Koszul sign rule. The signs in the unsuspended expression below refer to this convention, not to independent choices of signs for the terms.

\subsection{The first higher product and its Hochschild class}
\Needspace{11\baselineskip}
\begin{theorem}[First-product Torelli in all dimensions]\label{thm:firstproduct}
The marked data $(B_{k_*},m_2,m_{n+2})$ determine the polarized variety $(X,L)$. In fact, they recover the Chow form of the embedding by $L$, up to nonzero scalar, and the first higher product can be replaced by its class
\[
 \eta_X=[m_{n+2}]\in \operatorname{HH}^{n+2}_{-n}(B_{k_*}),
\]
where the notation records Hochschild arity and internal degree, using normalized cochains relative to the object idempotents. In particular, if two such marked Yoneda categories are identified and their first higher-product classes agree, their polarized varieties are isomorphic. No higher product of arity larger than $n+2$ is needed.
\end{theorem}
\begin{proof}
Degree counting gives $m_r=0$ for $3\le r\le n+1$ since nonzero terms require $r\equiv2\pmod n$. The first Stasheff identity involving the next product $u=m_{n+2}$ says $[b_2,\widehat u]=0$ in suspended notation, where $\widehat u$ is the coderivation of the suspended cochain. Thus $u$ is a normalized Hochschild cocycle of arity $n+2$ and internal degree $-n$.

Take an ordered tuple of $n+1$ sections of $L$, split into groups $s,t$ of sizes $k_*,\ell$. Denote by $K_s$ the Koszul complex with terms $L^i$ in degree $i-k_*$ and multiplicities $\binom{k_*}{i}$. Define $K_t$ similarly with length $\ell$. Regard these as twisted complexes over $B_{k_*}$ with upper triangular twisting matrices $\delta_s,\delta_t$ of adjacent degree-zero morphisms (before object shifts). Their Maurer--Cartan identities involve only $m_2$ because all higher operations on degree-zero entries vanish by degree. They represent the actual Koszul complexes, since the transfer to a nonnegatively graded dg model has no nonzero higher functor components on such entries. The twisted Hom differential has the usual signed expansion
\begin{equation}\label{eq:firstproductdifferential}
 D(h)=\sum_{a,b\ge0}\pm m_{a+b+1}(\delta_t^a,h,\delta_s^b),\qquad
 0\le a\le\ell,\quad 0\le b\le k_*.
\end{equation}
Hence only $m_2$ and $u$ can contribute. Indeed, for a term involving $u$ one must have $a+b=n+1$, so necessarily $a=\ell$ and $b=k_*$. If the morphism before shifts has Ext degree $q$, that term has Ext degree $q-n$ and increases the Koszul Hom column by $n+1$. Thus it has total degree one, and is zero on the degree-zero row. This works for every tuple, not just independent or general sections.

The resulting cohomology vanishes if the tuple has no common zero on $X$. Conversely, at a common zero $x$, choose $v\in V$ nonzero at $x$. The composition of the two extremal maps
\[
 K_s\longrightarrow\OO_X[k_*]
 \xrightarrow{v^{\ell}[k_*]}L^{\ell}[k_*]
 \longrightarrow K_t[k_*]
\]
is nonzero because its derived restriction to $x$ maps the one-dimensional lowest cohomology space of $K_s|_x^{\mathbf L}$ nontrivially to the one-dimensional highest cohomology space of $K_t[k_*]|_x^{\mathbf L}$ in degree $-k_*$. Here all differentials in the two restricted complexes are zero. Thus $D$ detects exactly the tuples with a common zero. In the common projective space $\PP(V^*)$, a point of $X$ is characterized by the condition that every $(n+1)$-tuple in its annihilator has a common zero. Indeed, for a point off $X$, hyperplanes through that point have no base point on $X$, and $n+1$ general such hyperplanes miss $X$. This recovers the embedded reduced variety.

The adjacent Hom identifications are unique up to a common linear change of coordinates and scalar rescalings of the objects, by the multiplication argument of Lemma~\ref{lem:foursectionincidence}. Such object rescalings act trivially on object-relative Hochschild cochains. Indeed, if the identification of object $i$ is multiplied by a unit $\lambda_i$, then a morphism from $i$ to $j$ is rescaled by $\lambda_j/\lambda_i$. In transport of a cochain along a composable path, the product of the input factors is exactly the factor for the output, so they cancel. This observation is valid over any commutative coefficient ring and will also apply in Section~\ref{sec:relative}.

We explain why only the Hochschild class matters, including for the linear tests on abstract classes used in Section~\ref{sec:lineargeometric}. For any normalized object-relative Hochschild cocycle $u$ of arity $n+2$ and internal degree $-n$ on $B_{k_*}$, put $D=D_2+D_u$ by \eqref{eq:firstproductdifferential}. Here $D_2$ preserves the original Ext rows and $D_u$ lowers the degree-$n$ row to the degree-zero row. The binary algebra and the first-order operation $\epsilon u$ define a strictly unital minimal $A_\infty$-structure over $\CC[\epsilon]/(\epsilon^2)$, because the suspended cocycle satisfies $[b_2,\widehat u]=0$. The Koszul twisting matrices still satisfy the Maurer--Cartan equations. The differential $D_2+\epsilon D_u$ on their Hom complex therefore squares to zero, giving $D_2^2=0$ and $D_2D_u+D_uD_2=0$. Moreover $D_u^2=0$ by the two-row property. Hence $D^2=0$ over $\CC$, without assuming that $u$ extends to a full higher structure.

Let $g$ have arity $n+1$ and internal degree $-n$ (shifted degree zero). We write $u'=u+[b_2,g]$ for the corresponding change of unsuspended cochain, with the commutator interpreted on the suspension. Over the dual numbers, the coalgebra map $1-\epsilon\widehat g$ intertwines $b_2+\epsilon\widehat u$ with $b_2+\epsilon\widehat u'$. Hats denote coderivation extensions. This follows by expansion to first order, since $[b_2,g]=b_2\widehat g-\widehat g b_2$. The induced map on twisted objects is the identity ($g$ vanishes on degree-zero entries). On their Hom complexes it is $1-\epsilon H_g$, with $H_g$ the signed sum of insertions of the two twisting matrices into $g$. Comparing coefficients gives
\[
 D_{u'}-D_u=D_2 H_g-H_gD_2.
\]
Each insertion contributing to $H_g$ uses exactly $n$ twisting entries, all of original Ext degree zero. It increases the Koszul Hom column by $n$ and lowers the original Ext degree by $n$, so $H_g$ has total degree zero and is zero on the degree-zero row. In particular $H_g^2=D_uH_g=H_gD_u=H_gD_2H_g=0$. Hence exactly, over the original field,
\[
 D_2+D_{u'}=(1-H_g)(D_2+D_u)(1+H_g).
\]
The change of basis preserves the increasing filtration by original Ext degree and induces the identity on its associated graded. In particular the map on row cohomology induced by $D_u$ depends only on the Hochschild class and is linear in it. The same calculation works over a commutative $\CC$-algebra, with the same two Ext degrees and normalized relative cochains. It involves only finite sums and no division by parameters. The first component beyond the linear term of a change of minimal model that can be nonzero has arity $n+1$ (by the two Ext degrees), so the first higher classes of the two models agree under the induced algebra identification. This proves the claimed gauge invariance and the polarized reconstruction. The assertion about the Chow form is established in the next theorem.
\end{proof}

\subsection{An explicit determinant construction of the Chow form}
Let $\mathcal P=V^{n+1}$ be the affine space of ordered tuples. The Chow form $\operatorname{Ch}_{X,L}$ in these coordinates is the irreducible polynomial, unique up to scalar, whose zero set is the tuples having a common zero on the embedded variety. On the locus of independent tuples, it is the usual Chow form of the Grassmannian of codimension-$n+1$ linear spaces, evaluated on the Pl\"ucker coordinates of the ordered hyperplane tuple. Its expression in tuple coordinates extends polynomially to the entire affine space, including dependent tuples, and is multihomogeneous of degree $L^n$ in each of the $n+1$ sections. The classical determinant-of-complex description of Chow forms is due to the general resultant and Chow-complex theory. See, in particular, \cite[Theorems~1.2 and~1.4]{EisenbudSchreyer}. The assertion here is that the necessary complex is computed using just the first higher-product class on the short marked block.

For precision, if $C^\bullet$ is a bounded complex of finite free modules over $A=\CC[\mathcal P]$, its determinant line is
\[
 \det C^\bullet=\bigotimes_i (\det_A C^i)^{(-1)^i},
\]
where exponent $-1$ denotes the dual line. If $C^\bullet$ is acyclic over $F=\operatorname{Frac}(A)$, the exact sequences of cycles and boundaries give the canonical acyclic trivialization $\varphi_F:(\det C^\bullet)_F\simeq F$. For a generator $\omega$ obtained from constant bases, set $\tau(C^\bullet)=\varphi_F(\omega)^{-1}\in F^*$. A change of these bases multiplies $\tau$ by a nonzero constant. With this convention its valuation at a height-one prime is the alternating sum of the cohomology lengths there (by decomposing over the corresponding discrete valuation ring into elementary two-term complexes). We take $\tau$ or its inverse so that the Chow divisor below has positive multiplicity.

\begin{theorem}[Chow determinant from the short block]\label{thm:chowdet}
Apply \eqref{eq:firstproductdifferential} to the universal tuple on $\mathcal P$. It gives a bounded complex of free $\CC[\mathcal P]$-modules, exact over the function field. The torsion determinant of this complex, choosing its inverse if necessary to use the positive divisor convention, is
\[
 c\,\operatorname{Ch}_{X,L},\qquad c\in\CC^*.
\]
In particular, the determinant recovers the Chow form with multiplicity one, not merely its set of zeros. The construction is unchanged up to constant factors by replacing $m_{n+2}$ by a cohomologous normalized cocycle.
\end{theorem}
\begin{proof}
In chosen constant bases the entries of $D_2,D_u$ are polynomials in the tuple coordinates. A nonnegatively graded \v{C}ech dg model of the line bundles, computed on a finite affine open cover with affine intersections, gives the actual relative derived Hom complex. We use the Alexander--Whitney cup product. All \v{C}ech complexes used in this construction can be taken with increasing indices. Transfer to the minimal model commutes with adjoining the polynomial parameters because the twisting matrices are finite triangular matrices, so all perturbation sums terminate. Thus the free complex is quasi-isomorphic over $\mathcal P$ to the relative derived pushforward of $K_s^\vee\otimes K_t$. The twisted map is a quasi-isomorphism since its finite filtration by Koszul columns has on each associated column the original cohomology quasi-isomorphism.

The algebraic \v{C}ech model and the global Dolbeault model are related by multiplicative quasi-isomorphisms through the analytic \v{C}ech--Dolbeault total complex on the analytifications of the affine intersections, using Stein vanishing and GAGA. These maps respect the marked objects and the cohomology identifications. The changes of minimal model in Theorem~\ref{thm:firstproduct} are polynomial in the tuple. The maps $1-H_g$ and $1+H_g$ are inverse maps. In each total degree the change of basis is triangular with identity diagonal for the two-row filtration, hence has determinant one. It preserves the torsion function in the fixed bases (and in particular its divisor).

On $X\times\mathcal P$ the incidence scheme $I$ is the common zero scheme of the universal $n+1$ sections. It is the total space over $X$ of a direct sum of $n+1$ copies of the kernel bundle of the surjection $V\otimes\OO_X\to L$. In particular, it is smooth and irreducible and has codimension $n+1$ in $X\times\mathcal P$. The universal Koszul complex resolves $\OO_I$. Indeed, if $K(s)$ denotes the ordinary Koszul resolution with terms $\bigwedge^a\CC^{k_*}\otimes L^{-a}$ in degree $-a$, then $K_s=K(s)\otimes L^{k_*}$ and $K(s)^\vee\simeq K(s)\otimes L^{k_*}[-k_*]\otimes(\det\CC^{k_*})^*$. The tensor product of the ordinary Koszul complexes for $s$ and $t$ is the ordinary Koszul complex for their concatenation. Consequently $K_s^\vee\otimes K_t$ is that resolution tensored by $L^\ell$ and shifted by $[-k_*]$, up to the displayed constant determinant factor. Its relative pushforward is therefore $\mathbf Rq_*(L^\ell|_I)[-k_*]$, up to that factor, for the proper projection $q:I\to\mathcal P$.

Write $N=\dim\mathcal P$. Then $\dim I=N-1$. Its image $D$ is irreducible of dimension $N-1$. To see this, choose a point $x\in X$ and $n$ general hyperplanes through $x$ cutting a finite subscheme of $X$, then a last hyperplane through $x$ missing all other points. Very ampleness permits these choices and permits the differentials at $x$ of the first $n$ sections to be independent. Thus there is a finite nonempty fiber of $q$, and the image is a divisor. The locus of tuples vanishing at two distinct points has dimension at most $N+2n-2(n+1)=N-2$, since very ampleness separates the two points. Also, at a general point of $I$ the differentials of the tuple span the cotangent space of $X$, as the system separates tangent vectors. It follows that the general fiber over $D$ is a single reduced point, and $q$ is generically of degree one.

Near the generic point of $D$, its fibers are finite, so the proper map is finite there. The pushforward has length one at the discrete valuation ring of $D$. Indeed, the map factors through the reduced divisor $D$ (the source is reduced), the generic fiber over $D$ has length one, and a line bundle has rank one on that fiber. No other codimension-one prime contributes to the pushforward, since the universal Koszul complex is exact outside $D$.

For a bounded generically acyclic complex over a discrete valuation ring, the valuation of its torsion determinant is the alternating sum of the lengths of its cohomology, up to the fixed choice of determinant convention. This follows by elementary divisor reduction over the discrete valuation ring. Here the only generic cohomology along $D$ has length one and occurs in degree $k_*$. More explicitly, $\tau(C^\bullet)$ has valuation $(-1)^{k_*}$ at $D$, so the positive-divisor determinant is $\tau(C^\bullet)^{(-1)^{k_*}}$. Its divisor on $\mathcal P$ is exactly $D$ with coefficient one. The coordinate ring of $\mathcal P$ is a polynomial unique factorization domain, so the rational torsion function differs from the irreducible defining polynomial of $D$ by a nonzero constant. This is the Chow form.

For the degree in one tuple variable, fix the other $n$ sections generally. They cut $L^n$ reduced points, and vanishing of the remaining section at each point gives a distinct hyperplane in its section space. To see the multiplicities after restriction, near a tuple with exactly one of these points the finite incidence projection is a closed immersion since the structure algebra of its one-point reduced fiber is generated by $1$, so Nakayama gives surjectivity of the structure map. With the other $n$ sections fixed and transverse, the remaining incidence condition is exactly evaluation of the last section at that fixed point. Thus the corresponding hyperplane occurs simply. This also proves the asserted multidegree.
\end{proof}

\subsection{Nonvanishing at the critical length}
The class that recovers the Chow form is always nonzero. The issue is that the section ring of a very ample line bundle need not be generated in degree one. We use the values of sections on a general finite linear section to control the relevant graded quotient.

\begin{corollary}[Nonvanishing for every very ample polarization]\label{cor:nonzeroeta}
For every very ample $L$ on a strict Calabi--Yau $n$-fold with $n\ge1$, the class $\eta_X$ is nonzero. In particular the marked dg category on $\OO_X,L,\ldots,L^{k_*}$ is nonformal.
\end{corollary}
\begin{proof}
Write $R_a=H^0(X,L^a)$ and $R=\bigoplus_{a\ge0}R_a$. Choose $n$ general sections $s_1,\ldots,s_n$ of $L$. By very ampleness and Bertini their common zero scheme $Z$ consists of $\deg_L X$ distinct points. Choose $t\in R_1$ nonvanishing on $Z$, and put $W=\langle s_1,\ldots,s_n,t\rangle$. We will show
\begin{equation}\label{eq:nogaps}
 (R/(W))_a=R_a/WR_{a-1}\ne0\qquad(1\le a\le n+1).
\end{equation}

Trivialize $L$ on $Z$ by $t$ and consider the subspaces
\[
 U_a=\{(u/t^a)|_Z:u\in R_a\}\subseteq H^0(Z,\OO_Z)=\CC^Z,\qquad a\ge0.
\]
Multiplication by $t$ gives $U_a\subseteq U_{a+1}$, and we have $1\in U_0$ and $U_1U_a\subseteq U_{a+1}$.

First, $U_n$ has codimension one. Twist the Koszul resolution of $\OO_Z$ by $L^n$, placing the term $L^n$ in column zero. The hypercohomology spectral sequence is
\[
 E_1^{-p,q}=\bigwedge^p\CC^n\otimes H^q(X,L^{n-p})
 \quad(0\le p\le n)
 \quad\Longrightarrow\quad H^{q-p}(Z,L^n|_Z).
\]
By Kodaira vanishing and strictness the only nonzero term above row zero is $E_1^{-n,n}\simeq\CC$. It has no incoming differential. A differential from it to row zero would have to advance $n+1$ columns, beyond the end of the complex. Hence this term survives. The other contribution to total degree zero is $E_\infty^{0,0}$, the image of the restriction map from $R_n$. Thus the cokernel of restriction is one-dimensional. The weaker fact $U_n\ne\CC^Z$ also follows from the Griffiths--Harris form of Cayley--Bacharach applied to $L^{\oplus n}$, since $K_X\otimes\det(L^{\oplus n})\simeq L^n$ \cite[Theorem~1.1]{EinLazarsfeld}.

Suppose that $R_a=WR_{a-1}$ for some $1\le a\le n+1$. On restriction to $Z$ only the generator $t$ of $W$ contributes, so $U_a=U_{a-1}$. It follows that $U_{a-1}$ contains $1$ and is stable under multiplication by $U_1$. Since $L$ is very ample, $U_1$ separates points of $Z$. A general element of $U_1$ then has pairwise distinct values on $Z$, and polynomial interpolation in this element gives every function on $Z$. We obtain $U_{a-1}=\CC^Z$, contradicting $U_{a-1}\subseteq U_n$. This proves \eqref{eq:nogaps}.

One can also read off the top value $\dim(R/(W))_{n+1}=1$. To see this, twist the exact Koszul complex of all $n+1$ sections by $L^{n+1}$. Now the unique term above row zero lies at $(-n-1,n)$ and has dimension one. Acyclicity forces its $d_{n+1}$ differential to be an isomorphism onto the rightmost row cohomology $(R/(W))_{n+1}$. Interpolation establishes nonvanishing in the smaller degree $\ell$ without a generation hypothesis.

Finally split the chosen tuple into groups of lengths $k_*$ and $\ell$. In the degree-zero row of $D_2$ the rightmost term is $\operatorname{Hom}(\OO_X,L^\ell)=R_\ell$ up to a constant line. The adjacent maps into it are multiplication by the sections in the two groups, so its row cohomology is $R_\ell/WR_{\ell-1}\ne0$. The full twisted Hom complex is acyclic because the tuple has no common zero. If $\eta_X=0$, the conjugation in Theorem~\ref{thm:firstproduct} would identify the full differential with $D_2$, whose two rows are independent. This contradicts the nonzero row cohomology. Formality would imply $\eta_X=0$.
\end{proof}

\section{Formality and the optimal number of objects}\label{sec:formality}

\subsection{Cyclic models and the formality threshold}
Write $\mathcal A_j(X,L)$ for the full marked dg category on $\OO_X,L,\ldots,L^j$. We call it formal if it is quasi-equivalent, with the indicated marking, to its cohomology category with zero differential. Equivalently, it admits a strictly unital minimal model with only the Yoneda multiplication. The distinction between $\mathcal A_j$ and its graded algebra $B_j$ is important here.
We use Polishchuk's cyclic Hodge transfer \cite[Section~1.6]{PolishchukHigher}. See also \cite{vanGarderen}. Fix a nowhere-zero holomorphic volume form $\Omega$ and a Hermitian metric on $X$ for which $|\Omega|$ is constant. If the squared norm for an initial metric is $q(x)$, multiply the metric by $q(x)^{1/n}$. The pairing used below is $\int_X\Omega\wedge\operatorname{tr}(\alpha\beta)$ with the graded composition convention. Equip $E=\bigoplus_{a=0}^j L^a$ with an orthogonal direct-sum metric. On the Dolbeault algebra of $\operatorname{End}E$, the Hodge contraction uses harmonic inclusion, projection and $h=\bar\partial^*G$, where $G$ is the Green operator. Right wedge multiplication by $\Omega$ identifies the $(0,*)$ and $(n,*)$ Dolbeault complexes isometrically up to a constant normalization and commutes with $\bar\partial$. It therefore intertwines their harmonic projections and Green homotopies. Denote the Serre pairing by $\langle-,-\rangle$ and the Dolbeault degree of $\alpha$ by $|\alpha|$. Applying the dual-bundle pairing identity of \cite[Lemma~1.2]{PolishchukHigher} to $\alpha$ and $\beta\wedge\Omega$ yields
\[
 \langle h\alpha,\beta\rangle=(-1)^{|\alpha|}\langle\alpha,h\beta\rangle,\qquad
 \langle ip\alpha,\beta\rangle=\langle\alpha,ip\beta\rangle.
\]
Here the trace pairs opposite Hom summands, and moving $\Omega$ to the left contributes the same constant sign on both sides of each identity. The pairing is graded cyclic for composition and satisfies the differential compatibility by Stokes' theorem. These identities are the cyclic contraction conditions. The cyclic transfer theorem \cite[Theorem~1.1]{PolishchukHigher} gives the cyclic minimal model for this pairing. The contraction preserves each Hom summand, has $hi=ph=h^2=0$, and the identity of each summand is harmonic. In the transfer trees any higher term containing an identity input vanishes. At its first multiplication the identity removes that input, after which $hi$, $h^2$ or $ph$ kills the term. Thus the resulting cyclic model is strictly unital relative to the ordered object idempotents.

\Needspace{12\baselineskip}
\begin{theorem}[Exact formality threshold]\label{thm:formalitythreshold}
Let $L$ be ample on a strict Calabi--Yau $n$-fold. Then $\mathcal A_j(X,L)$ is formal for $0\le j<k_*$. If $L$ is very ample, then for every $j\ge0$
\[
 \mathcal A_j(X,L)\text{ is formal}
 \quad\Longleftrightarrow\quad \eta_{X,j}=0
 \quad\Longleftrightarrow\quad j<k_*.
\]
In particular the first nonformal block has $\lfloor n/2\rfloor+2$ objects.

\end{theorem}
\begin{proof}
Suppose a higher product $m_r$ ($r\ge3$) of the cyclic model is nonzero. Pair it against a homogeneous morphism using the nondegenerate Serre pairing. There is then a nonzero cyclic tensor
\[
 \langle m_r(x_1,\ldots,x_r),x_{r+1}\rangle.
\]
The composable sequence is a closed walk on the object indices $0,\ldots,j$. No $x_i$ is a scalar multiple of an object identity. Strict unitality and multilinearity kill such inputs, and cyclicity moves any such last entry into a product input. Count its degree-zero and degree-$n$ entries by $a,b$, respectively. Degree zero entries strictly increase the index and each degree-$n$ entry decreases it by at most $j$ (allowing a loop). Closure gives $a\le jb$. The pairing degree condition and $a+b=r+1$ give
\begin{equation}\label{eq:cycliccount}
 nb+2-r=n,\qquad a=(n-1)b-n+3,\qquad r=n(b-1)+2.
\end{equation}
Thus $b\ge2$. For $n\ge2$ and $j\le\lfloor n/2\rfloor$ we have $n-1-j\ge0$, so
\[
 a-jb=(n-1-j)b-n+3\ge n+1-2j\ge1,
\]
a contradiction. For $n=1$ the only allowed $j$ is zero and \eqref{eq:cycliccount} gives $a=2>0=jb$, also impossible. Thus every higher product vanishes in the cyclic model, proving formality. In particular $\eta_{X,j}=0$ for $j<k_*$.

For $i\le j$, restrict normalized object-relative cochains to composable paths whose objects lie in $0,\ldots,i$. The output lies in the corresponding Hom space, and restriction commutes with the differential $[b_2,-]$. A marked minimal model restricts to a minimal model of the full subcategory, so the induced map satisfies
\[
 \operatorname{res}^{j}_{i}\colon\HH^{n+2}_{-n}(B_j)\longrightarrow
 \HH^{n+2}_{-n}(B_i),\qquad
 \operatorname{res}^{j}_{i}(\eta_{X,j})=\eta_{X,i}.
\]
If $L$ is very ample, Corollary~\ref{cor:nonzeroeta} gives $\eta_{X,k_*}\ne0$. Taking $i=k_*$ proves nonvanishing for every $j\ge k_*$. Since a nonzero first higher class obstructs formality, this proves both equivalences.
\end{proof}

\begin{remark}[The two-object case on a K3 surface]
For $n=2$ and $j=1$ the formality assertion also follows from Davison \cite[Lemma~4.5 and Corollary~4.9]{Davison}. Indeed, for the pair $\OO_X,L[-1]$ the two off-diagonal Ext spaces are concentrated in degree one, and each diagonal Ext space has one-dimensional components in degrees zero and two only. Thus the pair is a $\Sigma$-collection. Shifting the second object back preserves formality. The closed-walk argument above treats all dimensions at once.
\end{remark}

\begin{corollary}[Possible higher operations at the critical length]\label{cor:singlehigher}
Let $L$ be ample and take the critical block $j=k_*$. For odd $n\ge5$ or even $n\ge8$, the cyclic minimal model has no nonzero operations of arity greater than two except possibly $m_{n+2}$. For $n=6$ the only possibilities beyond $m_2$ are $m_8,m_{14}$. If $L$ is very ample, $m_{n+2}$ is nonzero. These statements concern the existence of such a cyclic model, not the vanishing of all higher operations in every gauge.
\end{corollary}
\begin{proof}
For $n=2h+1$, $k_*=h+1$, the necessary inequality $a-k_*b\le0$ in \eqref{eq:cycliccount} becomes $(h-1)(b-2)\le0$. For $h\ge2$ this forces $b=2$. For $n=2h$, $k_*=h+1$, it becomes $(h-2)b-2h+3\le0$. For $h\ge4$ this excludes $b\ge3$, and for $h=3$ it excludes $b\ge4$. Apply the formula for $r$ in \eqref{eq:cycliccount} and Corollary~\ref{cor:nonzeroeta}.
\end{proof}

\subsection{The two reconstruction bounds for complete intersections}

We now count the objects needed to distinguish all members of a fixed family. For each $j$ the marking is the ordered list $\OO_X,L,\ldots,L^j$. We say that the data at length $j+1$ \emph{distinguish the family} if an identification of the data of two members implies a polarized isomorphism. For thick subcategories an identification means a marked exact equivalence, with the enhancement respected when one is specified. For $(B_j,\eta_{X,j})$ it means a marked graded algebra isomorphism carrying one class to the other.

\Needspace{18\baselineskip}
\begin{theorem}[Exact reconstruction bounds for projective complete intersections]\label{thm:optimalCI}
Fix integers
\[
 2\le d_1\le\cdots\le d_c=D,\qquad
 \sum_{i=1}^c d_i=N+1,\qquad n=N-c\ge1 .
\]
Consider smooth complete intersections of this multidegree in $\PP^N$ with $L=\OO_X(1)$. The least number of consecutive marked objects that distinguishes this family is
\begin{equation}\label{eq:sharpCI}
 \boxed{\,1+\min\{k_*,D\}\,},\qquad k_*=\left\lfloor\frac n2\right\rfloor+1,
\end{equation}
for each of the following three choices of data.
\begin{enumerate}[label=\textup{(\roman*)},nosep,leftmargin=2.2em]
 \item the marked triangulated thick subcategory,
 \item the marked enhanced thick subcategory,
 \item the marked graded algebra $B_j$ together with $\eta_{X,j}$.
\end{enumerate}
For the marked graded algebra $B_j$ alone the least number is $D+1$. In particular, when $D>k_*$ the first possible higher arity $n+2$ is necessary and sufficient at the length in \eqref{eq:sharpCI}.
\end{theorem}
\begin{proof}
\emph{The information in the binary product.}
Adjunction gives $K_X\simeq\OO_X$. The Koszul resolution of $\OO_X$ on $\PP^N$ gives $H^q(X,\OO_X)=0$ for $0<q<n$, as well as the surjectivity of
\[
 H^0(\PP^N,\OO_{\PP^N}(a))\longrightarrow H^0(X,L^a)\qquad(a\ge0).
\]
Indeed, after twisting by $a$ the resolution has columns $-c,\ldots,0$ and cohomology rows $0,N$. Terms in row $N$ have total degree at least $N-c=n$. In total degree zero the row of global sections gives the quotient by the degree-$a$ part of the ideal generated by the equations. In particular $X$ is connected, and there are no linear relations. Set $V=H^0(\PP^N,\OO(1))=H^0(X,L)$.

For $1\le a\le j$ the degree-zero products along adjacent objects give the map
\begin{equation}\label{eq:idealpieces}
 \operatorname{Sym}^a V\longrightarrow\operatorname{Hom}(\OO_X,L^a),
 \qquad v_1\cdots v_a\longmapsto v_1\cdots v_a|_X .
\end{equation}
Under any marked graded algebra isomorphism the identifications of adjacent Hom spaces agree up to scalars by the multiplication argument in Lemma~\ref{lem:foursectionincidence}. Thus all the kernels $I_a(X)$ in \eqref{eq:idealpieces} are identified by a common linear change of coordinates. When $j=D$ these pieces generate the homogeneous ideal. This proves the upper bound $D+1$ for all four types of data, since the marked triangulated category already gives the graded algebra with composition. For (i)--(iii) the alternative upper bound $k_*+1$ follows from Theorems~\ref{thm:truncated} and~\ref{thm:firstproduct}.

\emph{Failure of the binary algebra below degree $D$.}
For $j<D$ the degree-zero part of $B_j$ depends only on the ideal pieces of degrees at most $j$. After a choice of trace, Serre duality identifies the degree-$n$ part with the dual bimodule of the degree-zero part. Two degree-$n$ elements have zero product. Thus it suffices to find two polarized members with the same ideal pieces in degrees below $D$ which are projectively inequivalent. Every polarized isomorphism extends to a projective coordinate change, since the embedding uses the complete linear system.

Suppose first that $D\ge3$. Fix general equations of degrees $d_1,\ldots,d_{c-1}$ cutting out a smooth integral variety $Y$, with $Y=\PP^N$ if $c=1$. Indeed, Bertini gives smoothness, and connectedness follows from the Koszul resolution. The same resolution shows that every divisor in $|\OO_Y(D)|$ is cut out by an ambient degree-$D$ form. Its smooth members form a nonempty open subset by Bertini. These divisors have identical ideal pieces in degrees below $D$.

To see that they cannot all be projectively equivalent, multiply sections of $\OO_Y(3)$ by a nonzero section of $\OO_Y(D-3)$. This is injective because $Y$ is integral. Each fixed equation contributes at most $N+1$ dimensions to the space of cubic relations. Hence
\[
 h^0(Y,\OO_Y(D))\ \ge\ h^0(Y,\OO_Y(3))
 \ \ge\ \binom{N+3}{3}-(c-1)(N+1)\ >\ (N+1)^2 .
\]
For the last inequality, $N+1=\sum_i d_i\ge2c+1$, and subtracting $(N+1)^2$ from the preceding lower bound gives at least $(N+1)(N^2-4N+6)/6>0$. Distinct divisors give distinct embedded subschemes. The family in the Hilbert scheme thus has dimension $h^0(Y,\OO_Y(D))-1$, larger than $\dim\operatorname{PGL}_{N+1}$. It cannot lie in a single orbit.

If $D=2$, then $N+1=2c$ and $c\ge2$. Vary the full space of quadrics in the nonempty open subset of $\operatorname{Gr}(c,\operatorname{Sym}^2 V)$ cutting out smooth complete intersections of codimension $c$. Each embedded scheme recovers this subspace as $I_2(X)$. The parameter dimension is
\[
 c\left(\binom{2c+1}{2}-c\right)=2c^3>4c^2-1=\dim\operatorname{PGL}_{2c}.
\]
Again there are inequivalent members, and their ideals have no pieces in degrees below two. This proves the binary lower bound in both cases.

\emph{The lower bound with higher operations.}
If $j<\min\{k_*,D\}$, Theorem~\ref{thm:formalitythreshold} makes the marked dg categories of the preceding examples formal. Their marked graded algebras agree, so their enhanced thick subcategories are both equivalent to the perfect category of the same graded algebra, with the summands of the free module corresponding to the marked objects. Forgetting the enhancement gives a marked triangulated equivalence, and the two classes $\eta_{X,j}$ vanish. Thus none of (i)--(iii) distinguishes the family at this length.

Finally, if $D>k_*$ the binary lower bound applies at $j=k_*$. All operations of arities $3,\ldots,n+1$ vanish by degree. This proves necessity of arity $n+2$ at the minimum length, and Theorem~\ref{thm:firstproduct} proves sufficiency.
\end{proof}

\begin{corollary}[Hypersurfaces]\label{cor:optimalhypersurface}
For smooth degree-$(n+2)$ hypersurfaces in $\PP^{n+1}$ the minimum in \eqref{eq:sharpCI} is $\lfloor n/2\rfloor+2$. All members have the same marked graded algebra for $j\le k_*$ up to isomorphism, and their marked enhanced thick subcategories are equivalent for $j<k_*$.
\end{corollary}
\begin{proof}
Here $D=n+2>k_*$. All the kernels in \eqref{eq:idealpieces} are zero for $a\le k_*$. The description of the top row by Serre duality and the formality theorem give the remaining assertions.
\end{proof}

\begin{example}[Reconstruction before nonformality]
For a smooth intersection of five quadrics in $\PP^9$ one has $n=4$, $D=2$ and $k_*=3$. The multiplication map on the first three objects determines the space of five quadrics, although the marked category on these objects is formal. The fourth object is the first to give a nonzero higher class. In dimension three, an intersection of four quadrics in $\PP^7$ instead has $D=k_*=2$. There the first nonzero higher class occurs at the minimum reconstruction length, but the binary algebra already determines the variety.
\end{example}

\section{Equations as linear Hochschild invariants}\label{sec:lineargeometric}
For Calabi--Yau hypersurfaces and balanced codimension-two complete intersections, the short binary algebra is independent of the defining equations. The incidence construction admits a linear refinement on this fixed algebra. We first describe its scalar hypersurface transgression and then construct the ambient equation and pencil embeddings by polynomial transfer.

\Needspace{15\baselineskip}
\subsection{The hypersurface equation as a transgression}
The determinant can be made especially explicit for hypersurfaces. Fix a vector space $V$ of dimension $n+2$ and the common marked graded algebra $B=B_{k_*}$ of Corollary~\ref{cor:optimalhypersurface}. On $P=\PP(V^*)$ let $0\to\mathcal W\to V\otimes\OO_P\to Q\to0$ be the tautological sequence, $Q=\OO_P(1)$. Here $\mathcal W$ has rank $n+1$.

\begin{theorem}[Scalar transgression for hypersurfaces]\label{thm:hightransgression}
For a smooth degree-$n+2$ hypersurface $X\subset P$, the relative Koszul transgression computed by $m_{n+2}$ is a bundle map
\[
 d_{n+1}:\det\mathcal W\otimes Q^{-k_*}\longrightarrow Q^\ell.
\]
After choosing a trace and trivializing the constant determinant line, it is the defining form $f_X\in\operatorname{Sym}^{n+2}V$ up to nonzero scalar. Its value at any chosen point, with a chosen splitting of the annihilator into the two Koszul groups and compatible trivializations, is linear in the normalized Hochschild cocycle representing $\eta_X$ and depends only on its cohomology class.

\end{theorem}
\begin{proof}
Take the universal Koszul complex for $\mathcal W\to L$ on $X\times P$, tensored by $L^\ell$ and shifted by $[-k_*]$. Its column for $\bigwedge^a\mathcal W\otimes L^{\ell-a}$ is $k_*-a$. The bottom row has only the terms with $0\le a\le\ell$. All positive exponents are smaller than the defining degree $n+2$, so the row is the degree-$\ell$ strand of the ordinary Koszul complex of $\mathcal W$ in $\operatorname{Sym} V$. Its sole cohomology is $Q^\ell$ in column $k_*$. By Serre duality and wedge duality the top row has sole cohomology $\det\mathcal W\otimes Q^{-k_*}$ in column $-\ell$, up to the constant duality line. All row ranks are constant. The only possible remaining differential is the displayed $d_{n+1}$, and base change to points holds because the two row cohomologies are bundles. Since $\det\mathcal W=\det V\otimes Q^{-1}$ and $k_*+\ell=n+1$, this differential is a section of $(\det V)^*\otimes Q^{n+2}$, after choosing the trace. It is nonzero off $X$ and zero at every point of $X$ by Theorem~\ref{thm:firstproduct}. Thus it is a scalar multiple of the defining form, with multiplicity one. For $n=3$, the section is a quintic form in five variables.

At an individual point choose an ordered basis of its annihilator and split it into the two groups. By the two-row calculation in Theorem~\ref{thm:firstproduct}, the map on row cohomology induced by $D_u$ is linear in any normalized Hochschild cocycle $u$ of arity $n+2$ and internal degree $-n$, and it is invariant under adding a normalized coboundary. For actual hypersurface classes, Koszul duality with the determinant line of the first group and the ordered basis identifies this map with the displayed transgression. The sign and line trivializations can be fixed independently of the equation. We do not need to glue these tests for arbitrary abstract classes over $P$. The dimension bound and a linear retraction will follow from the stronger equivariant embedding in Theorem~\ref{thm:geometricembedding}.
\end{proof}

\subsection{A fixed algebra and polynomial minimal models}
The two families have the following parameters.
\[
\begin{array}{c|c|c|c}
\text{number of equations }c&\dim V&\text{equation degrees}&n\\ \hline
1&n+2&d_1=n+2&n\ge1\\
2&2d&d_1=d_2=d\ge2&2d-3
\end{array}
\]
Let $P=\PP(V^*)$, $N=\dim P=n+c$, $k=k_*$, and $\ell=n+1-k$. In the second case $k=\ell=d-1$. In both cases $\sum_i d_i=N+1$ and $k<d_i$. For an ordered tuple of forms $\mathbf f=(f_1,\ldots,f_c)$, define the sheaf of differential graded algebras
\[
\mathcal K_{\mathbf f}^{-r}=
 \bigwedge^r\!\left(\bigoplus_{i=1}^c\OO_P(-d_i)\right),
 \qquad 0\le r\le c,\qquad d(e_i)=f_i .
\]
We use the exterior product and the differential given by contraction with the tuple of equations. Each local Koszul generator $e_i$ has cohomological degree $-1$ and equation weight $\mathbf e_i$, the $i$th standard basis vector of $\ZZ^c$. For a regular sequence this algebra resolves the structure sheaf of its zero scheme. For zero or nonregular tuples we work with the dg algebra itself.

Let $B=B_{n,c}$ be the marked graded category with objects $0,\ldots,k$ whose degree-zero morphisms from $a$ to $b$ are $H^0(P,\OO_P(b-a))$, and whose degree-$n$ morphisms are
\[
 H^N(P,\OO_P(b-a-N-1)).
\]
The multiplication is the ambient multiplication in the first row and its natural action on the second row, with the product of two second-row entries zero. The top row is the dual of the reversed bottom row tensored by $(\det V)^*$, by equivariant Serre duality on $P$ with $\omega_P=\det V\otimes\OO_P(-N-1)$ (we use the convention $H^0(P,\OO_P(1))=V$). In particular the $\operatorname{GL}(V)$-action on $B$ includes this determinant factor. We use the ordered Koszul generators to identify the top exterior power with $\OO_P(-N-1)$. No independent trace rescaling is implicit in this identification.

\begin{theorem}[Polynomial transfer on the fixed window]\label{thm:polynomialtransfer}
The ordered equations give a family of strictly unital marked minimal $A_\infty$ models on the same graded space $B$. Its multiplication $m_2$ is the fixed multiplication above. The operations can be chosen polynomial in the coefficients of the equations and satisfy
\begin{equation}\label{eq:weightpolynomial}
 m_r=0\quad(r\not\equiv2\bmod n),\qquad
 m_{2+qn}\text{ has multidegree }(q,\ldots,q)\quad(q\ge1).
\end{equation}
The first higher-product class $\eta(\mathbf f)=[m_{n+2}]\in\HH^{n+2}_{-n}(B)$ is independent of the transfer choices under the fixed ambient marking. It is $\operatorname{GL}(V)$-equivariant and multilinear in the $c$ forms. In the case $c=2$, it is alternating. Indeed a change of the ordered basis of the two equations by $A\in\operatorname{GL}_2$ multiplies it by $\det A$.
For a regular sequence these models compute the derived endomorphisms of the indicated line-bundle block on its zero scheme.
\end{theorem}
\begin{proof}
Take the ordered \v{C}ech complexes on a standard affine cover of $P$ of $\OO_P(b-a)\otimes\mathcal K_{\mathbf f}$, for all pairs of objects. The cup product, the exterior product, and the total differential make this a marked dg category $C_{\mathbf f}$. For a regular sequence its augmentation to the corresponding \v{C}ech model on the zero scheme is a quasi-isomorphism on all morphism complexes and respects composition. On the ambient dg category write the differential as $d_0+\delta_{\mathbf f}$, with $d_0$ the \v{C}ech differential (with totalization signs), and $\delta_{\mathbf f}=\sum_i\delta_i$ the equation differential. The product is independent of the forms and adds equation weights. Each $\delta_i$ lowers the $i$th weight by one and is linear in $f_i$.

At $\mathbf f=0$, for a subset $I$ of the generators the corresponding complex is the \v{C}ech complex of $\OO_P(b-a-\sum_{i\in I}d_i)$ shifted by $|I|$. The cohomology of line bundles on projective space implies that only the empty subset and the full subset contribute cohomology in our window. For $c=2$ the intermediate twists satisfy $-2d<b-a-d<0$ and are acyclic. For $c=1$ there is no intermediate subset. The empty subset contributes the degree-zero row and the full subset the degree-$N-c=n$ row specified above. Thus the cohomology of $C_0$ is $B$. The two rows have weights $\mathbf0$ and $\mathbf1=(1,\ldots,1)$, respectively.

Choose a contraction of $C_0$ to its cohomology $(i,p,h)$, relative to the object idempotents and preserving every equation weight. It can be chosen with $pi=1$, $1-ip=d_0h+hd_0$, $hi=ph=h^2=0$, by splitting cycles and boundaries over $\CC$ and choosing the identity representatives in weight zero. The ordinary homological perturbation lemma \cite{GugenheimLambeStasheff,MillerRahmati} applied to $\delta=\delta_{\mathbf f}$ gives perturbed maps $i_\delta=(1+h\delta)^{-1}i$, $p_\delta=p(1+\delta h)^{-1}$ and $h_\delta=h(1+\delta h)^{-1}$, with induced differential $p\delta(1+h\delta)^{-1}i$ on $B$ (for $1-ip=d_0h+hd_0$). All inverses are finite geometric sums, because each perturbation lowers total equation weight and weights are bounded. In particular these maps are polynomial in the equation coefficients. The perturbation formulas satisfy the contraction identities for $d_0+\delta$. The chosen identity representatives remain fixed since $\delta$ annihilates them.

The induced differential on $B$ vanishes. A map of degree one cannot connect its two rows except possibly from degree zero to degree one when $n=1$, but that would increase equation weight. This also proves that $B$ is the cohomology for every tuple. The identification is intrinsic since the increasing filtration by total equation weight has, in each of the two cohomological degrees, just one nonzero associated graded piece. The canonical edge identifications recover exactly the two displayed ambient rows. Thus a different contraction gives the same identifications on cohomology. These arguments work after extending coefficients to the polynomial parameter ring, since the original contraction was over $\CC$ and all perturbation sums are finite.

Transfer the fixed dg multiplication using the perturbed contraction and the usual finite rooted-tree formulas. The side conditions and the chosen identity representatives make the transfer strictly unital and object-marked. Every summand is a composition of weight-preserving maps (including the product, which adds input weights) and individual factors $\delta_i$. For a homogeneous term with $b$ inputs in the top row and output in row $\epsilon\in\{0,1\}$, the degree condition is
\[
 nb+2-r=n\epsilon,\qquad b-\epsilon=(r-2)/n.
\]
Weight accounting forces exactly $b-\epsilon$ occurrences of each $\delta_i$. Each such occurrence is linear in $f_i$. This gives \eqref{eq:weightpolynomial}. For $r=2$ no equation factor can occur, so the induced product is the fixed product on $B$. The transferred family has underlying free graded module $B$ over the parameter ring, and $m_1=0$ throughout. This is a polynomial family of minimal models, not a claim that every abstract deformation of $B$ comes from a zero locus.

The first higher-product cocycle is multilinear by \eqref{eq:weightpolynomial}. Its class is well defined because an isomorphism of minimal models inducing the identity on cohomology changes the first possible higher product only by a Hochschild coboundary, as in Theorem~\ref{thm:firstproduct}.

The cohomology identifications just proved are natural under projective linear changes of coordinates because the Koszul algebra, the equation-weight filtration, and the cohomology edge maps are natural. For the comparison under coordinate change, use the full ordered \v{C}ech complex (all index tuples), with the Alexander--Whitney cup product. Refinement maps are multiplicative on this complex, and restriction to the increasing-index complex is a multiplicative quasi-isomorphism for affine intersections. The common intersection refinement then gives weight-preserving dg comparisons inducing the canonical edge maps. This proves $\operatorname{GL}(V)$-equivariance of the class, although the chosen transfer itself need not be equivariant.

Finally, if $c=2$ and $\mathbf f'=A\mathbf f$, the map $e_i'\mapsto\sum_j A_{ij}e_j$ identifies the Koszul algebras. It induces the identity on the bottom row and multiplication by $\det A$ on the top row. For the first higher product $b-\epsilon=1$. The intertwining equation in cohomology is $S\circ u'=u\circ S^{\otimes(n+2)}$, where $S$ is the indicated map of graded spaces and equality means equality of classes. Its scalar ratio is $(\det A)^{b-\epsilon}=\det A$, hence $\eta(\mathbf f')=(\det A)\eta(\mathbf f)$. Swapping the two equations proves alternation.

As a check on the determinant twist, a central scalar $\lambda I\in\operatorname{GL}(V)$ acts on the morphisms from $a$ to $b$ in the bottom row by $\lambda^{b-a}$ and in the top row by $\lambda^{b-a-(N+1)}$. On an object-relative cochain of the first higher bidegree, the index differences telescope and there is exactly one more top input than top output. Thus the center acts on $\HH^{n+2}_{-n}(B)$ by $\lambda^{N+1}$, the same weight as on the equation parameters (in the balanced case, $N+1=2d$). In particular the induced projective action factors through $\operatorname{PGL}(V)$. The natural ambient $\operatorname{GL}(V)$-action and the separate change-of-equation-basis rule must not be confused with a choice of Serre trace on each individual variety.
\end{proof}

\subsection{Restriction to a point or a line}
To prove injectivity, we construct linear tests on $\HH^{n+2}_{-n}(B)$. Fix a quotient $V\twoheadrightarrow Q$ of dimension $c$, with kernel $W$ of dimension $n+1$, and let $P_Q=\PP(Q^*)\subset P$. Split an ordered basis of $W$ into two groups of lengths $k,\ell$. The two associated short Koszul complexes in the marked block yield the twisted Hom complex of Theorem~\ref{thm:firstproduct}. At this tuple its bottom and top row cohomologies can be identified with
\begin{equation}\label{eq:restrictedrows}
 H^0(P_Q,\OO_{P_Q}(\ell)),\qquad
 H^{c-1}(P_Q,\OO_{P_Q}(\ell-N-1)),
\end{equation}
up to the common constant line and shifts from dualizing the first Koszul complex. We fix the basis and volume of its source to remove that common factor. For $c=1$ these are one-dimensional. For $c=2$ they have dimension $d$. They occupy consecutive total cohomological degrees, the top-weight group in the lower degree.

\Needspace{11\baselineskip}
\begin{lemma}[A linear restriction test]\label{lem:lineartest}
Every class $u\in\HH^{n+2}_{-n}(B)$ determines, for the fixed quotient and Koszul choices, a linear map from the second space in \eqref{eq:restrictedrows} to the first. The map is linear in $u$. On $u=\eta(\mathbf f)$ it agrees, up to the fixed sign and constant-line identifications, with the last equation-weight differential in the hypercohomology of
\[
 \OO_{P_Q}(\ell)\otimes\mathcal K_{\mathbf f|_{P_Q}}.
\]
In particular it depends on the restricted equations alone, and the normalization is independent of the equations.
\end{lemma}
\begin{proof}
For a normalized cocycle representing $u$, the twisted Hom differential is $D_2+D_u$ of \eqref{eq:firstproductdifferential}. It squares to zero by the first-order argument in Theorem~\ref{thm:firstproduct}, which applies to the fixed algebra $B$ since it uses only the two Ext rows and the binary Koszul identities. The $D_2$ row cohomology is computed by the ambient ordinary Koszul complex on $W$ tensored by $\OO_P(\ell)$ in weight zero and by $\OO_P(\ell-N-1)$ in full weight, with the latter term placed in Koszul degree $-c$. Resolving the linear subspace $P_Q$ and using projective-space cohomology gives precisely \eqref{eq:restrictedrows}. The induced differential from the higher to the lower equation weight is linear in $u$. Changing $u$ by a normalized coboundary conjugates the twisted differential by a row-lowering change of basis with identity on the associated graded, as in Theorem~\ref{thm:firstproduct}. Hence the induced map on row cohomology is unchanged.

For the geometric class use the transfer of Theorem~\ref{thm:polynomialtransfer}. The induced functor to $C_{\mathbf f}$ sends the short twisted objects to the actual ambient Koszul complexes. On weight-zero inputs all perturbation terms vanish and the degree-zero inclusion is the global-section representative (the unique degree-zero cocycle of that class in weight zero). Its higher components on these inputs vanish, since weights cannot increase and the weight-zero \v{C}ech complexes are nonnegatively graded. On their Hom complexes its twisted map preserves the increasing weight filtration, by the same weight accounting as the transfer, and its associated graded is the map for $\mathbf f=0$. To identify the comparison on each associated weight, filter further by the Koszul column. On a fixed column the comparison is the linear term of the transfer functor at $\mathbf f=0$, hence induces the canonical cohomology identification for each pair of objects. The next differential is the binary Koszul differential. At weight zero its row cohomology occurs only in column $k$, and at full weight it occurs only in column $-\ell$, as computed in \eqref{eq:restrictedrows}. Every intermediate weight is acyclic. Thus the induced maps on the two surviving groups are the edge identifications just described. There is no extension ambiguity or equation-dependent change of basis.

In the ambient dg category the twisted Hom is, up to the common determinant line and shift, the \v{C}ech model of
\[
 K_W\otimes\OO_P(\ell)\otimes\mathcal K_{\mathbf f},
\]
where $K_W$ resolves $\OO_{P_Q}$ and uses the $n+1$ linear sections. The augmentation of $K_W$ to $\OO_{P_Q}$ commutes with the equation differential and is a quasi-isomorphism in each associated equation weight (all Koszul terms are locally free). Thus it compares the filtered complexes to the restricted Koszul algebra in the statement. For $c=2$ the intermediate weight is the acyclic bundle $\OO_{\PP^1}(-1)^{\oplus2}$. For $c=1$ there is no intermediate weight. The only differential connecting the two surviving groups uses exactly $c$ equation steps. Its comparison with $D_u$ on row cohomology uses the fixed edge identifications, proving the assertion for every tuple of equations. We only use these tests at fixed quotients, with no gluing assumption for abstract classes.
\end{proof}

\subsection{The point evaluation and the binary B\'ezout matrix}
For $c=1$, the restricted complex at a point is just multiplication by $f|_{P_Q}$. The tests of Lemma~\ref{lem:lineartest} therefore give ordinary evaluation of the hypersurface equation, including for singular and zero forms. For $c=2$, write $Q=\langle x,y\rangle$ and put $t=y/x$ on the affine chart $x\ne0$. Write the restricted equations as $F(t)=f_1(1,t)$ and $G(t)=f_2(1,t)$. The restricted Koszul complex, after twisting by $d-1$, has terms
\[
 \OO_{\PP^1}(-d-1)\longrightarrow\OO_{\PP^1}(-1)^{\oplus2}
 \longrightarrow\OO_{\PP^1}(d-1)
\]
in degrees $-2,-1,0$. Its only possible transgression is
\[
 H^1(\PP^1,\OO(-d-1))\longrightarrow H^0(\PP^1,\OO(d-1)).
\]
Use the usual two-chart \v{C}ech representatives $t^{-j}$, $1\le j\le d$, in the source, and $1,t,\ldots,t^{d-1}$ in the target. The terms $t^{-j}F(t)$ and $t^{-j}G(t)$ represent zero in the intermediate $H^1(\OO(-1))$. If $P_+$ denotes the nonnegative-power part of a Laurent polynomial, lifting the intermediate coboundaries and applying the other Koszul differential gives, with a consistent choice of signs,
\begin{equation}\label{eq:bezoutcolumns}
 t^{-j}\longmapsto G(t)P_+(t^{-j}F(t))-F(t)P_+(t^{-j}G(t)).
\end{equation}
Indeed the complementary negative-power parts define the lifts on the second chart. Since $GF-FG=0$, the resulting two local sections agree, and the expression has degree at most $d-1$. Summing the columns against $u^{j-1}$ gives the polynomial
\begin{equation}\label{eq:bezoutkernel}
 \operatorname{Bez}(F,G)(t,u)=\frac{F(t)G(u)-G(t)F(u)}{t-u}.
\end{equation}
Indeed $\sum_{j=1}^d P_+(t^{-j}F(t))u^{j-1}=(F(t)-F(u))/(t-u)$, and similarly for $G$. Thus the transgression is the classical binary B\'ezout matrix (up to one fixed sign). Classical resultant-complex and B\'ezoutian formulas are not new. See \cite{EisenbudSchreyer,DAndreaDickenstein}. The point here is their extraction from a linear test on the first higher-product class of a fixed finite marked category.

\Needspace{18\baselineskip}
\begin{theorem}[Canonical equation and Pl\"ucker embeddings]\label{thm:geometricembedding}
In the hypersurface case there is a natural $\operatorname{GL}(V)$-equivariant linear injection
\[
 \iota_1:\operatorname{Sym}^{n+2}V\lhook\joinrel\longrightarrow\HH^{n+2}_{-n}(B_{n,1}),\qquad f\longmapsto\eta(f).
\]
In the balanced codimension-two case, $n=2d-3$, there is a natural $\operatorname{GL}(V)$-equivariant linear injection
\[
 \iota_2:\bigwedge^2\operatorname{Sym}^d V\lhook\joinrel\longrightarrow\HH^{2d-1}_{-(2d-3)}(B_{2d-3,2}),
 \qquad f_1\wedge f_2\longmapsto\eta(f_1,f_2).
\]
Both maps use the ambient marking specified above. Their images are invariant under $\operatorname{GL}(V)$ and admit equivariant complements, not necessarily unique. Consequently
\begin{align*}
 \dim\HH^{n+2}_{-n}(B_{n,1})&\ge\binom{2n+3}{n+2},\\
 \dim\HH^{2d-1}_{-(2d-3)}(B_{2d-3,2})&\ge\binom{D}{2},\qquad D=\binom{3d-1}{d}.
\end{align*}
In particular, there is a (noncanonical) equivariant linear retraction from $\HH^{n+2}_{-n}(B_{n,1})$ to its equation space, sending $\eta(f)$ to $f$ under the ambient marking.
\end{theorem}
\begin{proof}
Linearity, alternation in the second case, and equivariance follow from Theorem~\ref{thm:polynomialtransfer}. For the first injection apply Lemma~\ref{lem:lineartest} at all one-dimensional quotients. The tests are evaluation on points of $P$. A form that vanishes on every point is zero.

For the second injection suppose $w\in\bigwedge^2\operatorname{Sym}^d V$ maps to zero. At each two-dimensional quotient $Q$ the test of Lemma~\ref{lem:lineartest}, by \eqref{eq:bezoutkernel} and linearity, is the B\'ezoutian of the restricted alternating tensor $w_Q$. The linear binary B\'ezout map is injective on $\bigwedge^2\operatorname{Sym}^d Q$. To see this, multiply its polynomial output by $t-u$ to recover the alternating bivariate polynomial of bidegree at most $(d,d)$, and homogenize in the two pairs of variables. Hence $w_Q=0$ for every $Q$.

An alternating tensor $w$ corresponds to an alternating bihomogeneous polynomial on $V^*\times V^*$, by the canonical injection of the exterior square into the tensor square. Every pair of independent vectors in $V^*$ spans a two-dimensional subspace, dual to one of our quotients. Thus the polynomial vanishes on every independent pair, and hence everywhere. Therefore $w=0$. This proof is linear on the full exterior square, not just on decomposable tensors.

The normalized Hochschild group in each indicated bidegree is a finite-dimensional rational $\operatorname{GL}(V)$-representation (the cochain spaces are finite-dimensional and the differential is equivariant). Complete reducibility gives the asserted equivariant complements and retraction. The dimension bounds follow from injectivity. No dimension equality or preferred complement is claimed.
\end{proof}

\begin{corollary}[The parameter loci of the two families]\label{cor:pluckergeometry}
With the fixed ambient marking, the projective classes of the first higher products of smooth Calabi--Yau hypersurfaces are exactly the smooth-form open subset of $\PP(\im\iota_1)$. For smooth balanced complete intersections they are exactly the smooth-complete-intersection open subset of the Pl\"ucker embedded Grassmannian
\[
 \operatorname{Gr}(2,\operatorname{Sym}^d V)\subset\PP(\im\iota_2).
\]
Two such geometric classes in the same $\operatorname{PGL}(V)$-orbit correspond to projectively equivalent polarized varieties, and conversely. The projectivization removes the scalar ambiguity in the equation, or the determinant of a basis change of the pencil. These assertions describe the geometric loci in the fixed marking, not the full moduli of $A_\infty$ structures on $B$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:geometricembedding}, the first locus is precisely the image of the space of smooth forms up to scalar. In the second case a nonzero decomposable tensor determines the two-dimensional pencil, and every pencil cutting out a smooth complete intersection gives that tensor up to scalar. Smoothness of the expected-dimensional complete intersection is an open condition, nonempty by Bertini. The injections are equivariant and projectively injective. Changes of coordinates and basis thus give exactly the stated orbit correspondence. Conversely any isomorphism of the polarized varieties induces the corresponding projective linear change of coordinates on the complete degree-one linear systems. The defining equation (respectively the degree-$d$ pencil) is the lowest-degree nonzero piece of the homogeneous ideal, and is recovered by this coordinate change.
\end{proof}

\Needspace{8\baselineskip}
\begin{corollary}[Sharp threshold for balanced complete intersections]\label{cor:balancedthreshold}
For smooth complete intersections of two degree-$d$ hypersurfaces in $\PP^{2d-1}$, $d\ge2$, the least length of a consecutive marked line-bundle block which reconstructs all members is exactly $d$ objects. In particular, three objects suffice and two do not for $(3,3)$ Calabi--Yau threefolds. The first higher-product class at the critical length has the Pl\"ucker description of Theorem~\ref{thm:geometricembedding}.
\end{corollary}
\begin{proof}
Here $D=d$ and $k_*=d-1$, so Theorem~\ref{thm:optimalCI} gives the required minimum. Since the equations have degree $d$, all members have the same marked graded algebra through $j=d-1$ up to isomorphism. At $j=d-1$, the injection of Theorem~\ref{thm:geometricembedding} determines the exterior product of the two equations in the ambient marking, hence their span.
\end{proof}

\begin{corollary}[The zero locus of the first class in the equation family]\label{cor:formalparameter}
For the derived Koszul models on the critical block, the hypersurface model is formal exactly when $f=0$. For the balanced two-equation model, it is formal exactly when $f_1,f_2$ are linearly dependent. These are statements on the ordered-equation family, including nonregular tuples, not a classification of all formal or nonformal $A_\infty$ structures on the graded algebra $B$.
\end{corollary}
\begin{proof}
If the first class is nonzero it obstructs formality. By Theorem~\ref{thm:geometricembedding}, it is zero exactly in the cases stated. For zero equation in the hypersurface family all higher products in Theorem~\ref{thm:polynomialtransfer} vanish. For dependent pairs an invertible basis change of the Koszul generators makes one equation zero. In that marking every higher product vanishes by the multidegree formula \eqref{eq:weightpolynomial}. Formality is preserved under the resulting dg isomorphism.
\end{proof}

\Needspace{16\baselineskip}
\begin{remark}[Concrete threefold consequence]
For the $(3,3)$ family one has $\dim V=6$, $\dim\operatorname{Sym}^3V=56$, and
\[
 \bigwedge^2\operatorname{Sym}^3\CC^6\lhook\joinrel\longrightarrow\HH^5_{-3}(B_{3,2}),\qquad
 \dim\HH^5_{-3}(B_{3,2})\ge1540.
\]
The geometric projective parameter locus is the smooth open subset of $\operatorname{Gr}(2,56)$, of dimension $108$ before taking the projective-coordinate quotient. To see the local test explicitly, write the restricted cubics $F(t)=\sum_{i=0}^3a_it^i$, $G(t)=\sum_{i=0}^3b_it^i$ and $p_{ij}=a_ib_j-a_jb_i$. In the bases of \eqref{eq:bezoutcolumns} the test is, up to the fixed sign,
\[
 \begin{pmatrix}
 p_{10}&p_{20}&p_{30}\\
 p_{20}&p_{30}+p_{21}&p_{31}\\
 p_{30}&p_{31}&p_{32}
 \end{pmatrix}.
\]
Its six independent entries recover all six binary Pl\"ucker coordinates. Taking all projective lines recovers the full alternating tensor. The quintic analogue is the $126$-dimensional subrepresentation of $\HH^5_{-3}(B_{3,1})$. In both cases the class depends linearly on the equation or pencil coordinates in the fixed ambient marking. The dimensions $126$ and $1540$ are lower bounds for the corresponding Hochschild groups.
\end{remark}

\section{Reconstruction over local Artin bases}\label{sec:relative}
Fix a very amply polarized strict Calabi--Yau $n$-fold $(X,L)$, with $n\ge1$, and let $R$ be a local Artin $\CC$-algebra with residue field $\CC$. Set $k=k_*$. We consider smooth projective polarized deformations of $(X,L)$ with specified identifications of their closed fibers. Their relative Ext algebras and minimal models carry the ordered markings as before. The relative Hochschild group means cohomology of normalized object-relative cochains over $R$, for the actual relative binary multiplication. Equality of relative classes is an equality in this cohomology over $R$ itself, not merely equality of classes after reduction to the closed fiber.

Equality of reduced Chow forms on complex points does not by itself imply separation of infinitesimal embedded deformations. We instead use the annihilator of the relative incidence module near simple tuples.

\Needspace{11\baselineskip}
\begin{theorem}[Relative short-block reconstruction]\label{lem:relativeincidence}
Let $(\mathcal X,L_R)$ and $(\mathcal Y,M_R)$ be smooth projective polarized deformations of $(X,L)$ over $R$ as above, with their very ample line bundles and closed-fiber identifications. Suppose their marked short graded algebras on the objects of indices $0,\ldots,k$ are isomorphic over $R$, and the isomorphism carries the first class $[m_{n+2}]$ to the first class of the other model. Then the polarized deformations are isomorphic over $R$. If the identification reduces to the identity of the marked algebra at the closed point, the polarized isomorphism can be chosen to reduce to the identity of $(X,L)$.
\end{theorem}
\begin{proof}
\emph{Relative models and base change.} All the cohomology spaces in question are finite free over $R$ and base-change compatible. Indeed the complexes of cohomology of the line-bundle differences are perfect, and on the closed fiber they have cohomology only in degrees $0,n$. A bounded minimal free representative over the local Artin base has ranks equal to the closed-fiber cohomology dimensions, by derived base change and minimality. For $n\ge2$ its terms are in nonadjacent degrees, so the differential is zero.

For $n=1$ a nontrivial power of the polarization has closed-fiber cohomology in a single degree, so the same conclusion holds. For the zero power in dimension one, the minimal representative is a complex $F^0\to F^1$ of rank-one free modules. The unit $R\to\mathbf R\Gamma(\mathcal X,\OO_{\mathcal X})$ is represented by an element of $F^0$ killed by the differential. It reduces to the unit generating $H^0(X,\OO_X)$. By Nakayama it generates $F^0$ over $R$, so the differential vanishes here as well. The argument is identical for $\mathcal Y$. In all cases the zero-differential representatives give freeness and base change to every quotient of $R$, in particular for the section spaces and the structure sheaf.

A finite affine cover with affine intersections computes the relative derived Hom complexes by bounded \v{C}ech complexes of flat $R$-modules (the family is smooth over $R$ and the sheaves are line bundles). Over a local Artin ring these modules are free. Since the cohomology is free, the bounded complexes split onto their cohomology with a contractible complement, by successive splittings starting at the last degree. The splittings can be taken relative to the object idempotents and with the identities as representatives, so homotopy transfer supplies relative strictly unital minimal models.

More precisely, for any quotient $R\to R/J$, tensoring the $R$-linear contraction $(i,p,h)$ with $R/J$ preserves the contraction and side identities. The affine \v{C}ech model after this tensor product is the \v{C}ech model of the base-changed family since affine intersections stay affine and their sections of the line-bundle differences commute with this base change. The finite transfer formulas at each arity therefore reduce to the transfer formulas for that family, with the canonical cohomology marking. A relative cocycle or coboundary also reduces at the cochain level. No isomorphism between base-changed Hochschild cohomology and the Hochschild cohomology of the reduction is required. Very ampleness and generation by the complete linear system persist over $R$. Also $H^0(\mathcal Y,\OO_{\mathcal Y})=R$ (the map from $R$ is an isomorphism by base change and Nakayama).

\emph{A common projective space.} We check that the identifications of the consecutive degree-zero Hom spaces give a single identification of section spaces, even over the nonreduced base. Write the consecutive isomorphisms as $A_i:V_R\to W_R$, where $V_R=H^0(\mathcal X,L_R)$ and $W_R=H^0(\mathcal Y,M_R)$. Compatibility with multiplication gives
\[
 A_i(u)A_{i+1}(v)=A_i(v)A_{i+1}(u).
\]
For $C=A_{i+1}A_i^{-1}$ this says $uC(v)=vC(u)$ for sections of $M_R$. On an open set where a section $u$ generates $M_R$, it follows that $C(v)=qv$ for all sections, with $q=C(u)/u$. The local functions $q$ agree on overlaps, hence give a global function in $R$. It is a unit since $C$ is invertible. Rescaling object identifications now makes all adjacent maps equal, without affecting the equality of relative Hochschild classes by the diagonal-conjugation observation in Theorem~\ref{thm:firstproduct}. No division in a function field of a nonreduced scheme is used. We can thus view both relative embeddings in $P_R=\PP(V_R^*)$. On reduction to the closed fiber Theorem~\ref{thm:firstproduct}, with this section-space identification, makes their embedded images equal.

\emph{Comparing the incidence schemes.} Consider the affine parameter space $\mathcal P_R=\operatorname{Spec}\operatorname{Sym}_R((V_R^{\oplus(n+1)})^*)$ of ordered hyperplane tuples, split into groups of lengths $k,\ell$. The two associated Koszul twisted complexes and the Hom complex between them are computed by the same formula as \eqref{eq:firstproductdifferential}, over $R$. By the degree and length bounds only $m_2$ and $m_{n+2}$ enter the differential. If the first cocycles differ by a relative normalized Hochschild coboundary (written $[b_2,g]$ in the convention of Section~\ref{sec:sharpthreshold}), the row-lowering change of basis $1-H_g$ in the proof of Theorem~\ref{thm:firstproduct} is still invertible over $R$ because its square-zero part lowers the original Ext degree by $n$. The commutator identity is a signed multilinear identity, so the proof applies over this base without a reducedness assumption. Thus the two universal Hom complexes are isomorphic over $\mathcal P_R$. One can equivalently compute them by a relative \v{C}ech dg model and finite upper triangular homotopy transfer. In particular, the relative comparison uses only the stated first-class data, not the higher products.

Here is a scheme-level interpretation near a simple incidence tuple on the closed fiber. For $\mathcal X$, the universal zero scheme
\[
 I_{\mathcal X}=\{(x,s)\in\mathcal X\times_R\mathcal P_R:\ s_0(x)=\cdots=s_n(x)=0\}
\]
is the vector bundle of tuples of sections in the kernel of evaluation over $\mathcal X$. Its embedding in $\mathcal X\times_R\mathcal P_R$ is regular of codimension $n+1$. Locally the equations are independent linear equations in the section parameters, since $L_R$ is generated. Koszul duality identifies the universal Hom complex with the derived pushforward to $\mathcal P_R$ of a line-bundle twist of $\OO_{I_{\mathcal X}}$, up to a fixed shift. As in Theorem~\ref{thm:chowdet}, the twist is $L_R^\ell$ on $I_{\mathcal X}$ and $M_R^\ell$ on $I_{\mathcal Y}$, up to a common constant line.

Fix an independent tuple $s$ on the closed fiber whose common linear space $\Lambda$ meets $X$ in exactly one reduced point $x$, with $T_xX\cap T_x\Lambda=0$. Such tuples exist through every $x$. Indeed, a very ample embedding of a strict Calabi--Yau $n$-fold has ambient dimension at least $n+1$, since it cannot be the whole of $\PP^n$. The general-position argument at the end of the proof supplies the required tuples.

Over a neighborhood of $s$ the incidence projection is finite, by properness and upper semicontinuity of fiber dimension. Its fiber at $s$ has length one. Consequently $\OO_{\mathcal P_R}\to\pi_*\OO_{I_{\mathcal X}}$ is surjective near $s$ by Nakayama. Thus there the projection is a closed immersion, also over the Artin base. The twist is invertible on this closed subscheme, so the annihilator of the sole pushforward cohomology sheaf is its full ideal sheaf. The isomorphism of universal Hom complexes therefore identifies the two incidence \emph{schemes} near every such simple tuple, not just their supports. On the central fiber these are smooth local hypersurfaces since the $n+1$ equations have rank $n$ in the $X$-directions, and their derivatives in the tuple directions are surjective. Over $R$ their local relative hypersurface equations can also be obtained by eliminating $n$ local coordinates on the smooth family.

\emph{Separation of embedded lifts.} Suppose two embedded lifts agree over $R/J$, where $J\mathfrak m_R=0$ and $J^2=0$. The difference of the two embedded lifts is a section
\[
 v\in H^0(X,N_{X/P})\otimes_{\CC} J
\]
by the usual local ideal description of embedded deformations of a regular immersion \cite[Chapter~I, Section~2]{HartshorneDeformation}. More explicitly, differences of lifts of local defining equations are homomorphisms from $\mathcal I_X/\mathcal I_X^2$ to $\OO_X\otimes J$. At a simple tuple as above, the corresponding difference of incidence hypersurfaces, evaluated at $s$ in the normal line to the central incidence, is the image of $v(x)$ in
\begin{equation}\label{eq:normaltest}
 T_xP/(T_xX+T_x\Lambda)\otimes J.
\end{equation}
Indeed, trivialize $L$ near $x$. Let $A:T_xP\to\CC^{n+1}$ be the map of the $n+1$ section derivatives, and let $E:T_s\mathcal P\to\CC^{n+1}$ be evaluation of tuple variations at $x$. The map $A$ is surjective with kernel $T_x\Lambda$, $E$ is surjective, and $A|_{T_xX}$ is injective. Choose a nonzero functional $\lambda$ annihilating $A(T_xX)$. If the embedded point is displaced by a lift $\widetilde v(x)$ of its normal displacement, the difference of the two eliminated incidence equations at $s$ is, up to a common nonzero scalar and sign, $\lambda A\widetilde v(x)$. Their common central conormal is $\lambda E$. To verify this formula, choose a left inverse $B$ to $A_X=A|_{T_xX}$. In a common system of local coordinates modulo $J$, the change in the incidence equations at $s$ is $A\widetilde v(x)$ up to a tangent correction $A_X u$, with $u\in T_xX\otimes J$. Solving the $n$ independent equations selected by $B$ gives $u=-BA\widetilde v(x)$. The remaining displacement is
\[
 \lambda(1-A_X B)A\widetilde v(x)=\lambda A\widetilde v(x).
\]
This is independent of $B$ and of the tangent component of the lift. Its kernel in $T_xP$ is $T_xX+T_x\Lambda$, as claimed in \eqref{eq:normaltest}. The calculation applies to lifts of a common nonreduced deformation because coefficients multiplying the difference in $J$ can be reduced modulo $\mathfrak m_R$. Equality of the two relative incidence ideals forces the image of $v(x)$ in \eqref{eq:normaltest} to vanish.

For every $x\in X$ there is a dense open set of codimension-$(n+1)$ linear spaces through $x$ having the simple incidence property. To see this, first take $n$ general hyperplanes through $x$, whose intersection with $X$ is finite and reduced at $x$. A further general hyperplane through $x$ avoids the remaining points. These choices are possible by very ampleness and the basepoint-free system on $X\setminus\{x\}$. The corresponding general tangent spaces $T_x\Lambda$ project to general hyperplanes in the normal vector space $N_{X/P,x}$. This is the ordinary open locus of subspaces disjoint from $T_xX$ in the Grassmannian of subspaces of $T_xP$. (In codimension one the projected hyperplane is zero.) The intersection of those hyperplanes is zero. Hence $v(x)=0$ for every $x$, and the two embedded lifts coincide.

Induct over a filtration of the Artin base by small extensions, starting with the common embedded closed fiber. The isomorphism of the free universal complexes restricts to each quotient of $R$, so the same incidence-ideal comparison holds at each step without a Hochschild base-change assertion. The recovered embeddings coincide over $R$ after the common change of coordinates. This proves the claimed polarized isomorphism. When the algebra identification is the identity on the closed fiber the common projective coordinate change reduces to the identity there. The isomorphism of the two polarizing line bundles induced by the common embedding can, if necessary, be multiplied by a lifted nonzero scalar to respect their specified closed-fiber identifications.
\end{proof}

\Needspace{9\baselineskip}
\begin{remark}[Relative nonvanishing]
The relative first class of any such deformation is nonzero on every block with $j\ge k_*$. Indeed, a relative coboundary reduces to a coboundary of the closed fiber by the cochain-level comparison in the proof. Restriction to the critical block would therefore contradict Corollary~\ref{cor:nonzeroeta}.

Theorem~\ref{lem:relativeincidence} uses equality of the relative classes over $R$ under a marked algebra identification. Reduction to the closed fiber alone cannot detect infinitesimal differences. The argument requires no base-change theorem for Hochschild cohomology.
\end{remark}

\Needspace{16\baselineskip}
\section{Conclusion and further questions}
For a very ample polarization the first nonformal block has $k_*+1$ objects. The class responsible for this failure of formality computes a Chow determinant and separates polarized deformations over local Artin bases. For a complete intersection the largest defining degree $D$ gives a second way to reconstruct the variety. The two methods yield the exact minimum $1+\min\{k_*,D\}$, saving $\max\{0,D-k_*\}$ objects compared with the marked Yoneda algebra alone.

Two questions concern the information carried by the class itself. Can one recognize which abstract Hochschild classes arise from polarized varieties, beyond the two linear descriptions in Section~\ref{sec:lineargeometric}? When does a geometric first class determine the full higher structure up to equivalence? A separate problem is to recognize the distinguished line bundles inside an unmarked triangulated category. The reconstruction results here retain the ordered marking throughout.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{Declaration of generative AI use}
The author used ChatGPT (OpenAI) for manuscript organization, exposition, literature searches, bibliographic checks, mathematical analysis, and preparation of the \LaTeX{} source. Its assistance included proposing and drafting the interpolation argument for nonvanishing without normal generation and the sharp bounds for fixed complete-intersection multidegrees. It also assisted with the Hochschild gauge and determinant arguments, cyclic transfer, polynomial transfer and equivariance, and reconstruction over local Artin bases. The author assumes full responsibility for the mathematical arguments, conclusions, references, and final text.

\end{document}